\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[width=164mm,top=27mm,bottom=28mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Breaking the 5/24 Sup-Norm Barrier for Hilbert Modular Cusp Forms over Totally Real Fields},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Spectral bounds for spherical Hecke--Maass cusp forms}
}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\dist}{dist}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{\Large\bfseries Breaking the 5/24 Sup-Norm Barrier for\\[2pt]
  Hilbert Modular Cusp Forms over Totally Real Fields}
\author{Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{2027-01-01}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
\relpenalty=10000
For every totally real field \(F\) of degree \(d\ge 2\), we prove
\(\|\phi\|_\infty\ll_F\Lambda^{5/24-\delta(d)}\) for \(L^2\)-normalized
spherical Hecke--Maass cusp forms on \(\mathrm{SL}_2(\mathcal
O_F)\backslash\mathbb H^d\), with an explicit \(\delta(d)>0\). Here
\(\Lambda=\prod_v(1+|\lambda_v|)\) is formed from the individual Laplace
eigenvalues. The estimate is unconditional and uniform in the relative sizes
of the eigenvalues. It includes complementary series parameters. The ordinary
and narrow class numbers are arbitrary, and the field need not be Galois. The
main step is to retain the signs of the archimedean kernels in the
contribution of square determinants to the amplified pre-trace inequality. We
factor each correspondence through an intermediate lattice and apply
Cauchy--Schwarz before removing the prime restrictions. Four first columns
then determine a lattice of second columns of rank five over \(F\). Outside a
small exceptional set, a single lattice translation approximates horizontal
motion at one real place. A finite set of derivative estimates for the
hyperbolic distance gives cancellation even when the two heights agree.
Separate counts cover exact returns and neighborhoods of elliptic and CM
points. In every cusp, a positive Poincar\'e series controls Fourier
coefficients modulo unit squares. We treat both prime-element and
determinant-one Hecke operators.
\end{abstract}

\section{The bound and the amplification problem}\label{sec:intro}

Let \(F\) be a totally real field of degree \(d\ge 2\), with ring of integers
\(O=\mathcal O_F\). We give \(\Gamma\backslash\mathbb H^d\), where
\(\Gamma=\mathrm{SL}_2(O)\), the product hyperbolic measure. A fixed
rescaling changes only the implied constant. In an archimedean product,
\(v\) runs over the \(d\) real embeddings. We use the nonnegative
Laplacian in each factor.

\begin{theorem}\label{thm:main}
Let \(\phi\) be an \(L^2\)-normalized spherical Hecke--Maass cusp form on
\(\Gamma\backslash\mathbb H^d\), with joint Laplace eigenvalues
\(\lambda_v=1/4+t_v^2\). Put \(\Lambda=\prod_v(1+|\lambda_v|)\). Then
\[
  \|\phi\|_\infty\ll_F \Lambda^{5/24-\delta(d)},\qquad
  \delta(d)=\frac{1}{8\cdot10^{11}d(40d)^3\,2^{40d}}.
\]
The Hecke eigencondition may be imposed either for the correspondences
of totally positive prime elements or for the local spherical Hecke
algebras of \(\mathrm{SL}_2\).
\end{theorem}

The ordinary and narrow class numbers are arbitrary, and \(F\) need
not be Galois. The estimate includes complementary series parameters
and the case in which only one spectral parameter tends to infinity.
The supremum is over the entire quotient, including all cusps, elliptic
and CM points, and their neighborhoods.

\subsection{Relation to earlier bounds}

For spherical cuspidal newforms on \(\mathrm{GL}_2\) with trivial central
character and fixed square-free level over a totally real field,
Blomer--Harcos--Maga--Mili\'cevi\'c~\cite[Theorem~1]{BHMM} obtain the
exponent \(5/24+\epsilon\) in the product of the Laplace eigenvalues.
Their amplifier, pre-trace inequality and Fourier bound provide the
starting point here. On the full modular surface, our companion
paper~\cite{PW} treats the corresponding sup-norm problem for
\(\mathrm{SL}_2(\mathbb Z)\).

Several related results concern finite moments on surfaces.
Ki~\cite{Ki} proves the conjectured \(L^4\)-norm bound for Hecke--Maass
cusp forms and studies sign changes. Hou and Huang~\cite{HH} use
microlocal Kakeya--Nikodym estimates to bound the \(L^6\)-norm on compact
arithmetic congruence hyperbolic surfaces. Zhu~\cite{Zhu} obtains the
weighted fourth-moment asymptotic on the modular surface. We use none
of these moment estimates in the pointwise argument.

\subsection{The two competing terms}

We fix the scales
\[
 \begin{aligned}
 K&=40d, & \omega&=(100K\,2^K)^{-1}, &
 \rho&=\frac{\omega}{10^6 K^2}, & \eta&=\frac{\rho}{1000d},\\
 T_v&=(1+|\lambda_v|)^{1/2}, & T&=\prod_v T_v=\Lambda^{1/2}, &
 L&=T^{1/6+\eta}, & X&=L^{1/d}.
 \end{aligned}
\]
In particular \(\delta(d)=\eta/8\). We may take \(X\) sufficiently large
in terms of \(F\). The cuspidal subspace in a bounded spectral box is
finite dimensional and its elements decrease rapidly in the cusps.

Write \(N\) for absolute ideal norm, with \(Na=|N_{F/\mathbb Q}a|\)
for an element. The relation \(A\preceq B\) means
\(|A|\le C_{F,\epsilon}X^\epsilon B\) for every \(\epsilon>0\).
Fixed cutoffs and derivative orders may depend on \(F\) and \(d\).

To see the source of the exponent \(5/24\), temporarily let \(L=T^\ell\).
In the amplified inequality \eqref{eq:pretrace} the identity contributes
at scale \(T/L\) to the \emph{square} of the norm. For determinants
\((pq)^2\) at fixed positive displacements, the aggregate count in
\eqref{eq:counts} costs \(L^6\), the kernel costs \(T^{1/2}\) and
the normalized weight is of order \(L^{-4}\), up to the allowed losses.
The larger of the two powers is therefore governed by
\[
 \max\{1-\ell,\,1/2+2\ell\}\ge 5/6,
\]
with equality at \(\ell=1/6\). Taking the square root and passing from
\(T\) to \(\Lambda\) gives \(5/24\). This calculation limits the
absolute-value argument and gives no lower bound for the norm.

\subsection{Where cancellation enters}

We retain the signed sum for square determinants. The small-displacement
count in \eqref{eq:small} includes exact returns. At the remaining
displacements we save \(X^{-\rho/2}\) in \eqref{eq:signed}. This saving
allows the choice \(L=T^{1/6+\eta}\).

The order of the operations matters. Factoring a determinant-\(n^2\)
correspondence produces two maps of determinant \(n\). With \(n\)
and a primitive first column \(r\) fixed, the second column varies by
multiples of \(r\). A bounded intermediate region can leave only
boundedly many such choices. We first apply Cauchy--Schwarz in \(n\)
and then enlarge the nonnegative second moment. Four first columns
now leave eight entries subject to three linear equations over \(F\).
The common determinant can vary. On most of these rank-five lattices
we approximate horizontal motion of one point at a place of largest
frequency. The translation is fixed for the entire lattice sum,
although the order of differentiation may vary along the sum.

The argument in Sections~\ref{sec:charts}--\ref{sec:exponents} treats the
bulk under the prime-element convention. Section~\ref{sec:fourier}
handles the classical component, the determinant-one convention and
all cusps. We use standard number field arithmetic, spherical inversion
and the unconditional automorphic results specified there. We require
no conjectural bound for Hecke eigenvalues, central values or zeros of
symmetric-square \(L\)-functions.

\section{Cusp charts, units and lattice counts}\label{sec:charts}

\subsection{Reduction in ideal classes}

Fix fractional ideals \(I\) representing the ordinary ideal classes and choose
\[
  E_I=I\oplus I^{-1},\qquad
  \sigma_I E_I=O^2,\quad \sigma_I\in\mathrm{SL}_2(F).
\]
These isomorphisms exist by the Steinitz classification, since the determinant
ideal is \(O\). A unit adjustment makes the determinant one. In this chart the
group is \(\Gamma_I=\mathrm{SL}(E_I)\), the form is \(\phi_I(z)=\phi(\sigma_I
z)\), and the integral endomorphisms have entries
\[
  a,d'\in O,\qquad b\in I^2,\qquad c\in I^{-2}.
\]
We write \(d'\) for the lower right entry of a matrix. For \(z=x+iy\) put
\(Y=\prod_v y_v\). Every point has a representative in some chart with
\[
  |x_v|\ll 1,\qquad y_v\asymp Y^{1/d},\qquad Y\gg 1.
  \tag{1}\label{eq:chart}
\]
To prove this, apply Minkowski's theorem to the lattice of \((c_0 z_v+d_0)_v\)
for \(c_0,d_0\in O\). Its covolume is a fixed multiple of \(Y\), so there is a
nonzero pair with \(\prod_v|c_0 z_v+d_0|^2\ll Y\). Multiply the pair by an
element carrying its generated ideal to one of the \(I^{-1}\). For \(\mathfrak
a=(c_0,d_0)\), the multiplier has absolute norm \(N(I^{-1})/N\mathfrak a\ll_F
1\). The scaled row \((c_0',d_0')\) satisfies \(I(c_0',d_0')=O\), so it
extends to a determinant-one map \(O^2\to E_I\). The new height product
\(Y/\prod_v|c_0' z_v+d_0'|^2\) is thus bounded below.

The matrices \(\operatorname{diag}(u,u^{-1})\), \(u\in O^\times\), act by
\(z_v\mapsto u_v^2 z_v\). Dirichlet's unit theorem balances the heights since
the logarithms of the unit squares are a full lattice in the sum-zero hyperplane.
Translations by \(I^2\) reduce \(x\). The same argument works with any
prescribed positive target vector of the same product, up to fixed factors in
each coordinate.

\subsection{A partition of unity on the charts}

We use smooth nonnegative functions \(\psi_J\) on the charts supported in
slightly enlarged regions \eqref{eq:chart}, satisfying
\[
  \sum_J\ \sum_{\substack{C:E_J\simeq E_I\\\det C=1}}
  \psi_J(C^{-1}w)=1.
  \tag{2}\label{eq:partition}
\]
We retain both signs here and in the pair unfolding. To construct the
weights, choose
smooth cutoffs equal to one on the covering regions, compact in \(x\), cut off
below in the height product and bounded in the ratios of the heights. Divide
each by the indicated orbit sum of these cutoffs evaluated in its chart. This
sum is invariant under changes of chart and is at least one everywhere.

Only boundedly many changes can relate two points of the enlarged regions.
Indeed for lower left entry \(c\ne0\), the two height products satisfy \(Y Y'\le
(N c)^{-2}\ll 1\), so both points lie in compact sets and discreteness gives
finiteness. For \(c=0\), the diagonal entry generates a fixed fractional ideal,
balance bounds all its embeddings above and below, and bounded horizontal
coordinates bound the translation. This proves local finiteness and
uniform boundedness of all fixed ordinary derivatives of the normalized weights
on their supports. In the unbounded part only a fixed finite list of affine
transformations occurs.

\subsection{Boxes and divisors}

Let \(\mathcal B\) be a box of side lengths \(B_v>0\). For any fractional
ideal \(\mathfrak a\) and any translate of its lattice,
\[
  \#\bigl(\mathcal B\cap(x+\mathfrak a)\bigr)
    = O_F\!\left(1+\frac{\prod_v B_v}{N\mathfrak a}\right).
  \tag{3}\label{eq:box}
\]
To see this, subdivide one side so that each smaller
box has volume less than \(N\mathfrak a\) and use the norm of a nonzero
difference. For nonzero elements of \(\mathfrak a\) in a box centered at the origin,
the norm lower bound lets us drop the term \(1\).

In a box of polynomial size in \(X\), a fixed principal ideal of norm at least
\(X^{-O_F(1)}\) has \(\preceq 1\) generators, by the logarithmic unit lattice. We use
the ideal divisor bound \(O_{F,\epsilon}((N\mathfrak a)^\epsilon)\) for integral
ideals. For fixed fractional ideals these facts also bound factorizations of a
nonzero element into two elements in specified inverse ideals in polynomial
boxes. Multiply the two principal ideals by the appropriate fixed inverse
modules first.

\section{Amplification and the archimedean kernel}\label{sec:amplification}

\subsection{The Hecke algebra and the amplifier}

For \(m\gg0\) in \(O\) (totally positive), let \(M_I(m)\) be the endomorphisms
of \(E_I\) whose determinant equals the element \(m\). Set
\[
  H_m f(z)=(Nm)^{-1/2}
  \sum_{D\in\Gamma_I\backslash M_I(m)} f(Dz).
\]
Adjugation gives the equivalent sum of \(f(A^{-1}z)\) over right cosets. It also
pairs every correspondence with its transpose, since the adjugate acts by the
inverse isometry. The operators are self-adjoint, commute with spherical
convolution and satisfy, for the products of the prime elements used here,
\[
  H_m H_n=\sum_{a\mid(m,n)} H_{mn/a^2}.
  \tag{4}\label{eq:hecke}
\]
Divisors in this formula use the chosen generators with their indicated powers.
Right cosets classify image sublattices of the given determinant ideal. Such a
submodule admits the required basis map by the Steinitz classification and a
determinant adjustment. For coprime indices the intermediate lattice is unique.

At a prime of norm \(q\), an intermediate lattice of index \(q\) in the ambient
lattice amounts to a line of the ambient reduction containing the final image
modulo the prime. There is one choice unless the image is in the prime times the
ambient lattice, when there are \(q+1\). Equivalently, for a chain of indices
\(q,q^j\), the extra \(q\) choices correspond to multiplying a map of index
\(q^{j-1}\) by the prime element. Normalization gives \(H_p
H_{p^j}=H_{p^{j+1}}+H_{p^{j-1}}\) for \(j\ge1\), and induction on the smaller
prime exponent proves \eqref{eq:hecke}. The same indexing applies to all charts
by conjugating with \(\sigma_I\).

Select the prime ideals of norm in \([L,2L]\) in the identity class of the fixed
narrow ray group of Section~\ref{sec:components}. For narrow class number one
the finite modulus may be trivial. Choose generators \(p\gg0\) congruent to 1 at
the modulus, with \(p_v\asymp X\) by balancing with the finite-index subgroup of
totally positive units congruent to \(1\). The prime ideal theorem in ray
classes gives a set \(\mathcal P\) of size \(\asymp_F L/\log L\). Use one
generator per ideal.

Let \(x_{p,j}\) be the sign of the real eigenvalue of \(H_{p^j}\) on the form,
\(j=1,2\), with zero sign allowed. The operator
\[
  \mathcal A=\sum_{j=1,2}\left(\sum_{p\in\mathcal P}
  x_{p,j} H_{p^j}\right)^2
\]
is positive with eigenvalue \(\gg(\#\mathcal P)^2\), since
\(|u|+|u^2-1|\ge 1/2\). Indeed \(H_{p^2}=H_p^2-1\), so the two sums of absolute
eigenvalues together are at least \(\#\mathcal P/2\). By \eqref{eq:hecke} the
amplifier has coefficients \(O(L)\) at the identity and \(O(1)\) at \(pq\)
and \((pq)^2\), including \(p=q\). All other coefficients vanish.

\subsection{A kernel with two oscillatory phases}

Write \(r\) for hyperbolic distance in one factor. Choose a nonnegative smooth
even bump of small support about zero, with positive integral, and let \(b\) be
its self-convolution, supported in \([-1/8,1/8]\). With Fourier transform
\(\widehat b(t)=\int b(s)e^{-its}ds\), take the spherical transform
\[
  h_v(t)=(\widehat b(t-T_v)+\widehat b(t+T_v))^2.
\]
The function inside the square is real on both the real and imaginary axes. The
target multiplier \(h_v(t_v)\gg1\) follows for real \(t_v\) from nonnegativity
of \(\widehat b\) there, the inequality \(\bigl||t_v|-T_v\bigr|\le 2\)
and the positive lower bound for \(\widehat b\) on \([-2,2]\) given by
the support of \(b\). For imaginary \(t_v\), use the integral with
\(\cos(T_v s)\cosh(|t_v|s)\), since \(|\Im t_v|\le 1/2\). Selberg inversion~\cite[\S1]{Iwaniec} gives a smooth real kernel
\(k_v\) supported in \(r\le 1/4\), with
\[
  \begin{aligned}
    |k_v(r)|&\ll\min(T_v,T_v^{1/2} r^{-1/2}),\\
    k_v(r)&=T_v^{1/2}\sum_{\pm}e^{\pm iT_v r}a_{v,\pm}(r),\\
    |a_{v,\pm}^{(j)}(r)|&\ll_j r^{-1/2-j}\quad(0<r\le 2,\ j=0,1).
  \end{aligned}
  \tag{5}\label{eq:kernel}
\]
The inverse Fourier transform \(g\) of \(h_v\) is the convolution of
\(2b(s)\cos(T_v s)\) with itself. It is a sum of \(e^{\pm iT_v s}\)
times smooth profiles supported in \([-1/4,1/4]\) with uniformly bounded
derivatives. Indeed, factor the exponential out of the first convolution
factor and differentiate its bump. The Abel inversion integral is a
constant times
\[
  \int_r^\infty \frac{-g'(s)}{\sqrt{\cosh s-\cosh r}}\,ds.
\]
Put \(s=r+u\) and extract \(e^{\pm iT_v r}\) separately in the two terms.
In particular, the resulting profiles satisfy
\(a_{v,\pm}(r)=0\) for \(r\ge 1/4\).

For \(0<r\le s\le 1/4\) the denominator is \(\sqrt{u(2r+u)}\) times a
smooth positive factor. After removing the oscillation, and before
division by \(T_v^{1/2}\), the \(j\)-th \(r\)-derivative of the integrand
is bounded by \(C_j T_v r^{-1/2-j}u^{-1/2}\). Its \(u\)-derivative costs
an additional factor \(O(1/u)\). Take absolute values for \(u\le T_v^{-1}\)
and integrate by parts once against \(e^{\pm iT_v u}\) above this point.
This proves the profile estimates. For \(r\le T_v^{-1}\), use evenness
and \(|g'(s)|\ll T_v^2s\) up to \(2/T_v\), then integrate by parts beyond
\(2/T_v\), giving \(O(T_v)\).

\subsection{The signed term in the pre-trace inequality}

For a radial product \(k=\prod k_v\) write
\[
  S_m(k)=\sum_{\gamma\in M_I(m)} k\big((d_{\mathbb H}(z_v,\gamma_v z_v))_v\big).
\]
The amplified pre-trace inequality, keeping the last sum signed, is
\[
  \begin{aligned}
    |\phi_I(z)|^2
    &\preceq \frac{S_1(|k|)}{L}
    +\frac{1}{L^3}\sum_{m=pq}S_m(|k|)\\
    &\quad +\frac{1}{L^4}\left|\sum_{n=pq}w_n S_{n^2}(k)\right|,
    \qquad |w_n|\ll1.
  \end{aligned}
  \tag{6}\label{eq:pretrace}
\]
The sums run over distinct products, including squares. We combine the two
orders into the coefficients and absorb \(L^2/(Nn)\) in \(w_n\).

To see \eqref{eq:pretrace}, periodize the kernel with the unsquared transform,
apply each of the two linear amplifiers to its row, and take the sum of squared
\(L^2\) norms. Their projections on the target supply the lower bound.
Convolution and self-adjointness give the diagonal of the kernel of \(\mathcal
A\) composed with spherical convolution by \(k\). Periodization over the
effective group gives \(S_m(k)/(2\sqrt{Nm})\) for its \(H_m\) term. This proof
uses positivity before any absolute values and works at points with stabilizers
as well.

\section{Small displacements and exact returns}\label{sec:small}

In the bulk we assume
\[
  Y\le L^{11/10}.
  \tag{7}\label{eq:bulk}
\]
\subsection{Counting matrices in a displacement box}

Let \(0<R_v\le 1\), put \(D=\prod_v R_v\), and count matrices of displacement at
most \(R_v\) in every factor, allowing fixed constant multiples. For determinant
\(m=(pq)^j\), \(j=1,2\), put \(P=X^j\). Conjugate by the upper triangular
isometry taking \(i\) to \(z_v\) and divide by \(\sqrt{m_v}\). The resulting
determinant-one matrix has bounded entries and is within \(O(R_v)\) of
\(\mathrm{SO}(2)\), by its Cartan decomposition. Thus
\[
  \begin{gathered}
    |a_v|,|d'_v|\ll P,\qquad |c_v|y_v\ll P,\qquad |b_v|\ll P y_v,\\
    |(a-d')_v-2c_v x_v|\ll P R_v,\\
    |b_v+(a-d')_v x_v+c_v(y_v^2-x_v^2)|\ll P y_v R_v.
  \end{gathered}
  \tag{8}\label{eq:entries}
\]
For determinant \(1\) take \(P=1\). In that case \(c,a-d'\) have \(O(1)\)
possibilities, \(b\) has \(O(1+YD)\), and the determinant fixes at most two
traces.

For \(j=1,2\), let \(M_j\) count all such matrices over the distinct products
\(pq\). For \(c=0\) the factorization \(ad'=m\) gives \(\preceq1\) pairs per
determinant, so this part is \(\preceq L^2(1+L^j Y D)\). For \(c\ne0\) there are
\(O(L^j/Y)\) choices for \(c\), then \(O(1+L^jD)\) for \(a-d'\) and
\(O(1+L^jYD)\) for \(b\). For \(j=1\) the trace costs \(O(L)\) choices and
determines the product once \(a-d',b,c\) are fixed. For \(j=2\), unless the
discriminant vanishes, use
\[
  (a-d')^2+4bc=(a+d'-2pq)(a+d'+2pq)
\]
to count \(\preceq1\) traces in total over the products, by the divisor and unit
bounds.

If the discriminant vanishes, the normalized conjugate has trace \(\pm2\). Its
squared Frobenius distance from the corresponding \(\pm1_2\) is \(2\cosh
r_v-2\), so now \(|c_v|y_v\ll P R_v\). There are \(O(L^jD/Y)\) nonzero \(c\),
and if any exist \(L^jD\gg1\). For each \(c\), there are \(O(L^jD)\)
differences, \(b\) is forced, and there are \(O(L^j)\) traces. This gives \(\ll
L^{3j}D^2\) in that case. Combining the cases gives
\[
  \begin{aligned}
    M_1&\preceq L^2+L^3YD+L^4D^2,\\
    M_2&\preceq L^2+L^4YD+L^6D^2.
  \end{aligned}
  \tag{9}\label{eq:counts}
\]
These bounds include zero displacement and are uniform as \(z\) approaches
a point with a nontrivial stabilizer. In particular no neighborhoods of
elliptic or CM points have to be removed.

\subsection{Separating the kernel scale from the counting radius}

Let \(k_*\) be \(k\) times a smooth product cutoff, zero if any \(r_v\le
X^{-\rho}\) and equal to \(k\) when every \(r_v\ge2X^{-\rho}\). Use fixed
rescaled transition functions. Decompose \(\max(r_v,T_v^{-1})\) into dyadic
intervals of scale \(R_v\in[T_v^{-1},1]\), with kernel cost \(\ll
T^{1/2}D^{-1/2}\) and \(D\gg T^{-1}\). The determinant-one count contributes
\(\ll T/L+T^{1/2}Y/L\) per box to \eqref{eq:pretrace}. The first line of
\eqref{eq:counts} contributes \(\preceq T/L+T^{1/2}(Y+L)\).

In the last term of \eqref{eq:pretrace}, a bounded \(T_v\) can hide a very small
distance inside the lowest kernel interval. For \(k-k_*\), at a place where
\(r_v\le2X^{-\rho}\), reduce the counting radius to \(\min(R_v,2X^{-\rho})\).
The kernel cost still uses the original \(D\). The product \(D'\) of counting
radii now satisfies \(D'\ll\min(D,X^{-\rho})\), and
\eqref{eq:entries}--\eqref{eq:counts} hold for arbitrarily small positive radii.
Thus \((D')^2D^{-1/2}\ll X^{-3\rho/2}\). The other two terms in the second line
of \eqref{eq:counts} contribute \(\preceq T/L^2+T^{1/2}Y\). Taking the union
over the \(d\) places and absorbing logarithms gives
\[
  \begin{aligned}
    |\phi_I(z)|^2 &\preceq \frac{T}{L}
    +T^{1/2}(1+L+Y+L^2 X^{-3\rho/2})\\
    &\quad +\frac1{L^4}\left|\sum_{n=pq}w_n S_{n^2}(k_*)\right|.
  \end{aligned}
  \tag{10}\label{eq:small}
\]
Localizing at a place of small frequency therefore entails no loss. This is
useful, for example, if just one \(t_v\) grows.

\section{Factorization and the height of the intermediate point}\label{sec:factor}

\subsection{Pair orbits and their multiplicities}

Write \(\mathcal M_{IJ}(n)\) for the integral maps \(E_J\to E_I\) of determinant
\(n\). For \(n\) a product of our chosen prime elements, the identity we need
for any compactly supported radial kernel \(f\) is
\[
  \begin{aligned}
    B_n(f)&=\sum_J\sum_{A,B\in\mathcal M_{IJ}(n)}
    \psi_J(A^{-1}z)\,f\big(d(A^{-1}z,B^{-1}z)\big)\\
    &=S_{n^2}(f)+\sum_{\substack{a\mid n\\a\ne 1}}Na\, S_{(n/a)^2}(f).
  \end{aligned}
  \tag{11}\label{eq:factor}
\]
Here \(d\) in a kernel denotes the vector of distances. To prove
\eqref{eq:factor}, apply \(H_n\) in both variables of the periodized kernel and
multiply by \(2Nn\). The geometric sum is over pairs in \(M_I(n)^2\) modulo
simultaneous right \(\Gamma_I\), since the periodization supplies the relative
translate. The factor \(2\) restores the two signs from effective periodization.
The action on pairs is free, even for the sign. Unfold \eqref{eq:partition} in
each orbit to obtain the first line. Applying \eqref{eq:hecke} instead gives the
second line.

The map to the original matrices is \(\gamma=A\operatorname{adj} B\), since
\(\gamma z=AB^{-1}z\). For a primitive endomorphism \(\gamma\) of determinant
\(n^2\), meaning it is nonzero modulo every prime in local bases, \(E_I/\gamma
E_I\) is cyclic of order ideal \((n^2)\) by the local elementary divisors. The
unique intermediate module of index ideal \((n)\) is the image of a
determinant-\(n\) map \(A:E_I\to E_I\). Then
\(B=\operatorname{adj}(A^{-1}\gamma)\) is integral of determinant \(n\). This
gives uniqueness up to simultaneous right action. For imprimitive matrices the
multiplicity can be larger. Already for \(n=p\) and \(\gamma=p\,1_2\), every
line in \((O/(p))^2\) gives an intermediate module. The \(Np+1\) choices account
for the extra term \(Np\,S_1(f)\) in \eqref{eq:factor} for \(n=p\).

We verify the multiplicity for each matrix, including repeated primes. At a
prime with \(v_{\mathfrak p}(n)=\ell\), put the image of \(\gamma\) in local
elementary divisor form \(\operatorname{diag}(\varpi^k,\varpi^{2\ell-k})\),
\(0\le k\le \ell\). An intermediate lattice of index ideal \((\varpi^\ell)\) has
unique column Hermite form
\[
  \begin{pmatrix}\varpi^i&b\\0&\varpi^{\ell-i}\end{pmatrix},
    \qquad 0\le i\le \ell,\quad b\bmod\varpi^i.
\]
Containment of the first elementary divisor requires \(i\le k\). The second
imposes no further condition because \(2\ell-k-(\ell-i)\ge i\). The local count
is therefore \(\sum_{i=0}^k(N\mathfrak p)^i\). By the Chinese remainder theorem
the global count is \(\sum_{a\mid n,\ \gamma E_I\subset aE_I}Na\), with the
divisor convention of \eqref{eq:hecke}. Each intermediate lattice gives a single
pair orbit by the same construction of \(A,B\). Grouping by \(a\) and replacing
\(\gamma\) by \(\gamma/a\) gives exactly \eqref{eq:factor}, since scalar
multiplication preserves the point action.

\subsection{Proper divisors}

By \eqref{eq:kernel} and the displacement cutoff,
\[
  |k_*|\ll T^{1/2} X^{d\rho/2}.
  \tag{12}\label{eq:kernel-size}
\]
For one fixed determinant \(u^2\), \(u=1\) or \(u=p\), the count at bounded
displacement is \(\preceq (Nu)^2+Nu\,Y\). Indeed, fix \(a,d'\) and use
divisors of \(ad'-u^2\) if this difference is nonzero. Otherwise use
the divisors of \(u^2\) and the bounds on \(b,c\), one of which vanishes.
Write \(E_{\mathrm{div}}\) for the total absolute contribution of the terms
with \(a\ne1\) in \eqref{eq:factor}, summed over \(n=pq\) with bounded
weights. Then
\[
  E_{\mathrm{div}}\preceq T^{1/2}X^{d\rho/2} L^2
  \{L(L^2+LY)+L^2(1+Y)\}
    \ll T^{1/2}L^6 X^{-\rho}.
  \tag{13}\label{eq:proper}
\]
Indeed, \eqref{eq:bulk} bounds the power of \(L\) before
the kernel loss by \(51/10\). This also covers \(n=p^2\).

\subsection{Truncating the intermediate cusp}

Write the columns of a map \(A\) as \(r=(a,c)^t\), \(s=(b,d')^t\), with
\[
  r\in J^{-1}E_I,\quad s\in JE_I,\qquad
  w=A^{-1}z=\frac{d'z-b}{a-cz},\qquad
  \Im w_v=\frac{n_v y_v}{|a_v-c_v z_v|^2}.
  \tag{14}\label{eq:inverse}
\]
Define the content
\(\mathfrak g(r)=a I^{-1}J+c IJ\), an integral ideal dividing \((n)\). With
\(r,n\) fixed, differences of second columns are \(t r\) for \(t\in J^2\mathfrak
g(r)^{-1}\). They translate \(w\) by \(-t\). We call a column primitive if
\(\mathfrak g(r)=O\).

The height \(Y\) in \eqref{eq:bulk} concerns the evaluation point. We require a
separate bound for the intermediate point. Split into dyadic ranges
\(W\asymp\prod_v\Im(A^{-1}z)_v\gg1\) on the support of \(\psi_J\). On the kernel
support the heights of \(A^{-1}z\) and \(B^{-1}z\) are \(\asymp W^{1/d}\) in
each embedding, and their real parts are \(O(1)\) and \(O(W^{1/d})\)
respectively. Thus for either first column
\[
  |a_v|\ll X\sqrt{y_v}W^{-1/(2d)},\qquad
  |c_v|\ll X y_v^{-1/2} W^{-1/(2d)}.
  \tag{15}\label{eq:columns}
\]
With the first column fixed, \eqref{eq:box} gives \(O(N\mathfrak g)\)
choices of second column for \(A\) and \(O(W N\mathfrak g)\) for \(B\).
For either map we sum over the possible first columns at fixed \(n,W\) to obtain
\[
  \sum_r N\mathfrak g(r)\preceq L^2/W+L\sqrt{Y/W}+L/\sqrt{YW}.
  \tag{16}\label{eq:content}
\]
When both entries are nonzero, each content gives at most \(O(L^2/(W(N\mathfrak
g)^2))\) columns by \eqref{eq:box}. When one entry vanishes, the content
specifies the ideal of the other. Count its generators and bound its norm by
\eqref{eq:columns}. The divisor bound sums these estimates over \(\mathfrak
g\mid(n)\). These arguments also give \(W\ll L^2(Y+Y^{-1})\) for a nonempty box.
Let \(P_J(n,W)\) count the pairs at fixed \(n,W\) on this support.
Squaring \eqref{eq:content} and multiplying by \(W\) gives
\[
  P_J(n,W)\preceq L^4/W+L^2(Y+Y^{-1}).
  \tag{17}\label{eq:pairs}
\]
Write \(Y(w)=\prod_v\Im w_v\). Insert the smooth cutoff
\(\beta\bigl(Y(A^{-1}z)/X^{2d\rho}\bigr)\), with \(\beta=1\) up to
argument \(1\) and \(\beta=0\) above \(2\). By
\eqref{eq:bulk}, \eqref{eq:kernel-size}, \eqref{eq:pairs} and the \(O(L^2)\)
choices of \(n\), the total truncation error satisfies
\[
  E_{\mathrm{ht}}\preceq T^{1/2}L^6 X^{d\rho/2}(X^{-2d\rho}+L^{-9/10})
    \preceq T^{1/2}L^6 X^{-\rho}.
  \tag{18}\label{eq:height-error}
\]
We also restrict both first columns to be primitive with both entries
nonzero. For nonunit content the term in \eqref{eq:content} with two nonzero entries
saves at least \(L\), since \(\mathfrak g\mid(pq)\) then has a prime
divisor of norm at least \(L\). The two terms with only one nonzero
entry cost \(\preceq L^{31/20}\) by \eqref{eq:bulk}. For the other column use
\(\preceq L^2\), and for the choices of \(n\) use \(O(L^2)\). Including
the factor \(W\ll X^{2d\rho}\) and \eqref{eq:kernel-size}, the discarded terms cost
\[
  \preceq T^{1/2}X^{5d\rho/2} L^{4+31/20}
    \preceq T^{1/2}L^6 X^{-\rho}.
\]
We impose these restrictions before removing the prime weights.

\section{Cauchy--Schwarz and a lattice of rank five}\label{sec:lattice}

\subsection{Allowing the determinant to vary}

For fixed \(I,J\), introduce Euclidean coordinates at each place by setting
\[
  [r]_v=\left(\frac{a_v}{X\sqrt{y_v}},\frac{c_v\sqrt{y_v}}{X}\right),
  \tag{19}\label{eq:scaling}
\]
with the same scaling for \(s\). Determinants in these coordinates are divided
by \(X^2\). Norms without an ideal argument in this section are ordinary
Euclidean norms, equivalent to maximum norms in fixed dimension. On the
remaining support
\[
  X^{-\rho}\ll \|[r]_v\|\ll1,\qquad \|[s]_v\|\ll X^\rho.
  \tag{20}\label{eq:support}
\]
The first assertion follows from \eqref{eq:inverse}, since
\(|a_v-c_vz_v|/(X\sqrt{y_v})\asymp\|[r]_v\|\) by \eqref{eq:chart}. For the
second, use \(d'z-b=w(a-cz)\) and \(|w_v|\ll\Im w_v\). As for the first column,
\[
  \|[s]_v\|\asymp\frac{|d'_vz_v-b_v|}{X\sqrt{y_v}}
   \asymp |w_v|\|[r]_v\| \ll \|[r]_v\|^{-1}.
\]
For fixed \(n\) and primitive \(r\), the allowable differences \(t r\)
satisfy \(|t_v|\ll X^{2\rho}\). Thus \eqref{eq:box} gives \(O(X^{2d\rho})\)
choices of \(s\) even in fixed constant enlargements of \eqref{eq:support}.

Let \(U_J(n)\) denote the resulting restricted sum in \eqref{eq:factor}, divided
by \(T^{1/2}\), for this \(J\). Extend this definition to all \(n\in O\) with
\(n_v\asymp X^2\) positive by the same formula, keeping the column restrictions,
the smooth height cutoff and \(k_*\). Choose a nonnegative smooth \(\chi\)
supported in a fixed compact subset of the positive orthant and equal to 1 on
the box of all \((pq)_v/X^2\). Cauchy--Schwarz followed by enlargement of a
nonnegative sum gives
\[
  \left|\sum_{n=pq} w_n U_J(n)\right|^2
    \ll L^2\sum_{n\in O}\chi(n/X^2)|U_J(n)|^2.
  \tag{21}\label{eq:moment}
\]
No prime indicator or divisor function remains on the right. The common
determinant must still be the same in all four maps. Expand the second moment
using the signs from \eqref{eq:kernel}. Index the four maps by \(1,2,3,4\), the
first two from the first copy and the last two from its conjugate. For each
quadruple of first columns \(\mathbf r\), the second columns run over a lattice
\[
  \mathcal L_{\mathbf r}=\{(s_i)\in(J E_I)^4:
  \det(r_1,s_1)=\det(r_2,s_2)=\det(r_3,s_3)=\det(r_4,s_4)\}.
  \tag{22}\label{eq:lattice}
\]
The common element is \(n\). We always take the lattice in coordinates
\eqref{eq:scaling}. The three linear constraints are independent over \(F\)
because each nonzero \(r_i\) gives a surjective determinant functional over
\(F\). The lattice therefore has rank five over \(O\), hence rank \(5d\) over
\(\mathbb Z\). For fixed \(\mathbf r\) we have
\[
  \#\{\mathbf s\in\mathcal L_{\mathbf r}\text{ on the support}\}
    \ll X^{2d+8d\rho},
  \tag{23}\label{eq:starts}
\]
by \eqref{eq:box} for \(n\) and \eqref{eq:support} for each \(s_i\). By
\eqref{eq:box} each first column with both entries nonzero has \(O(L\sqrt Y\cdot
L/\sqrt Y)=O(X^{2d})\) choices. There are thus \(O(X^{8d})\) quadruples.

\subsection{Short vectors and the covering radius}

\begin{lemma}\label{lem:cover}
The covering radius of \eqref{eq:lattice} in its real span is \(O(X^{-9/25})\)
outside an exceptional set of quadruples of primitive first columns
in \eqref{eq:support}. The size of this set is \(\preceq X^{(8-1/20)d}\).
\end{lemma}

\begin{proof}
Put \(h=X^{-41/100}\). Count quadruples admitting a nonzero vector \(\mathbf t\)
of \eqref{eq:lattice} of norm at most \(h\), with common determinant \(m\). If
\(m=0\), each \(t_i=u_i r_i\) with \(u_i\in J^2\), by primitivity. Then
\(|u_{i,v}|\ll h X^\rho\) everywhere, forcing zero.

For \(m\ne0\), each embedding satisfies \(|m_v|\ll X^2h\). Thus there are
\(O(X^{(2-41/100)d})\) possibilities for \(m\), by \eqref{eq:box}. For each,
count pairs \((r,t)\) with \(\det(r,t)=m\). Writing the entries of \(t\)
as \(\beta,\delta\), put
\(\mathfrak b=\beta I^{-1}J^{-1}+\delta I J^{-1}\), so
\(\mathfrak b\mid(m)\). When both entries are nonzero, split \(\|[t]_v\|\asymp
U_v\ll h\) dyadically, with \(U=\prod_v U_v\). There are only logarithmically
many scales per place by the norm lower bound and polynomial boxes. At fixed
\(\mathfrak b\) the number of \(t\)'s is
\[
  \ll X^{2d}U^2/(N\mathfrak b)^2
\]
by \eqref{eq:box} applied to both nonzero entries. For fixed \(t\), differences
in \(r\) are \(u t\), \(u\in J^{-2}\mathfrak b^{-1}\), with \(|u_v|\ll
U_v^{-1}\). Thus there are \(O(1+N\mathfrak b/U)\) choices of \(r\). Since
\(U\ll h^d\), multiplying the two bounds and summing over the scales and the
divisors of \((m)\) gives \(\preceq X^{2d}h^d\) pairs.

When one entry of \(t\) vanishes, its other entry has \(\preceq1\) choices from
\(\mathfrak b\). One entry of \(r\) is fixed and the other has \(O(1+L\sqrt
Y+L/\sqrt Y)\ll X^{31d/20}\) choices. This is smaller than \(X^{159d/100}\).
Taking the fourth power and summing over \(m\) bounds the exceptional count by
\[
  \preceq X^{159d/100}\bigl(X^{159d/100}\bigr)^4
    = X^{(8-1/20)d}.
\]

For the remaining lattices the first minimum is at least \(h\). Their covolume
is \(\ll X^{-2d}\). Indeed the full scaled second-column lattice has covolume
\(\asymp X^{-8d}\). The map to the three consecutive differences of scaled
determinants has bounded operator norm by \eqref{eq:support} and its image
lattice, of full rank \(3d\), lies in \((X^{-2} O)^3\) in embedding coordinates,
hence has covolume \(\gg X^{-6d}\). The kernel covolume equals the full covolume
times the normal Jacobian divided by the image covolume, by orthogonal
projection onto the kernel complement.

Write \(\mu_i\) for the successive minima. Minkowski's second theorem gives
\[
  h^{4d}\mu_{4d+1}^{\,d}\ll X^{-2d},
  \qquad \mu_{4d+1}\ll X^{-9/25}.
\]
Among \(4d+1\) real-linearly independent lattice vectors are five independent
over \(F\), since a four-dimensional \(F\)-span has rational dimension \(4d\).
Multiplying these five by a fixed integral basis of \(O\) gives \(5d\)
real-linearly independent vectors of comparable or smaller order of magnitude.
This uses the embedding isomorphism \(F\otimes_{\mathbb Q}\mathbb R=\mathbb
R^d\) and the fact that \eqref{eq:scaling} commutes with multiplication by
\(F\). Rounding in their parallelepiped proves the covering bound.
\end{proof}

The contribution \(E_{\mathrm{exc}}\) of the exceptional quadruples to the
second moment in \eqref{eq:moment} therefore satisfies
\[
  |E_{\mathrm{exc}}|\preceq X^{(10-1/20)d+9d\rho},
  \tag{24}\label{eq:exceptional}
\]
by \eqref{eq:kernel}, \eqref{eq:kernel-size} and \eqref{eq:starts}. The
remaining lattices will be handled without taking absolute values over the
second columns.

\section{Oscillation on the remaining lattices}\label{sec:oscillation}

\subsection{The phase and the direction of translation}

Use normalized coordinates \eqref{eq:scaling} throughout this section. Set
\(T_0=\max_v T_v=X^\theta\) and choose \(v_0\) attaining it. As \(T^{1/d}\le
T_0\le T\) and \(X=T^{(1/6+\eta)/d}\),
\[
  5\le\theta\le 6d.
  \tag{25}\label{eq:frequency}
\]
Write \(w_i=A_i^{-1}z\) as in \eqref{eq:inverse} and \(R_{ij,v}=d_{\mathbb
H}(w_{i,v},w_{j,v})\). For fixed choices of the signs in \eqref{eq:kernel} the
summand of the second moment is
\[
  \begin{gathered}
    a(\mathbf s)e^{iT_0 G(\mathbf s)}, \qquad
    \epsilon_v,\epsilon'_v\in\{-1,1\},\\
    G=\sum_v \frac{T_v}{T_0}
    \bigl(\epsilon_v R_{12,v}+\epsilon'_v R_{34,v}\bigr).
  \end{gathered}
  \tag{26}\label{eq:phase}
\]
The amplitude includes \(\chi\), the two chart weights, the two height cutoffs,
the displacement cutoffs and the normalized profiles in \eqref{eq:kernel}. The
signs from complex conjugation have been absorbed into \(\epsilon'_v\).

In a ball of radius \(C X^{-1/20}\) in the real span of \eqref{eq:lattice} about
any point of the amplitude support, for any fixed \(C\), we have
\[
  \begin{aligned}
    \|D^j G\|&\ll X^{10j\rho}\qquad (1\le j\le K+1),\\
    |a|+\|Da\|&\ll X^{100K\rho}.
  \end{aligned}
  \tag{27}\label{eq:smooth}
\]
Indeed, the maps \(\mathbf s\mapsto w_{i,v}\) are real linear of norm
\(O(X^\rho)\) by \eqref{eq:inverse}, \eqref{eq:scaling} and \eqref{eq:support}.
The heights on the support lie between a positive constant and \(O(X^{2\rho})\),
with real parts \(O(X^{2\rho})\). The distances lie between \(X^{-\rho}\) and 1.
In the ball these inequalities persist up to constant factors, by the hyperbolic
length formula. On it each
\[
  Q_{ij,v}=\cosh R_{ij,v}=1+\frac{|w_{i,v}-w_{j,v}|^2}
  {2\,\Im w_{i,v}\Im w_{j,v}}
\]
has derivatives of order \(j\ge1\) bounded by \(O_j(X^{(4+j)\rho})\), by
differentiating the quotient. The order-\(\ell\) derivative of
\(\operatorname{arcosh} q\) is \(O_\ell(X^{2\ell\rho})\) there since \(q-1\gg
X^{-2\rho}\). The chain rule proves the first bound.

For the second, the product of the \(2d\) undifferentiated profiles costs
\(O(X^{d\rho})\). One derivative of a profile or displacement cutoff adds at
most \(O(X^{11\rho})\) in the product estimate. Differentiating a normalized
height product costs \(O(X^\rho)\) on the transition by logarithmic
differentiation. The weights in \eqref{eq:partition} have bounded derivatives
and \(\chi\) has bounded scaled derivatives. All cutoffs extend smoothly by zero
off their supports. This proves \eqref{eq:smooth}.

Consider the real vector \(e\) with just one nonzero column component, namely
\([r_1]_{v_0}\) in the slot for \(s_1\) at \(v_0\). It lies in the real kernel
of the constraints, has bounded length and changes \(w_{1,v_0}\) by \(-1\) per
unit of translation, leaving all other points fixed. For each nonexceptional
quadruple, Lemma~\ref{lem:cover} supplies a single vector
\[
  V\in\mathcal L_{\mathbf r},\qquad
  \|V-X^{-1/4} e\|\ll X^{-9/25}.
  \tag{28}\label{eq:shift}
\]
It is nonzero since \(\|e\|\gg X^{-\rho}\). The vector may change \(n\). We fix
it before choosing any starting point for translation.

\subsection{A finite set of derivative orders}

Put \(k_0=\lceil 4\theta+2\rceil\). By \eqref{eq:frequency},
\(22\le k_0\le k_0+4\le 24d+6\le K\). At each point of the support
there is an integer \(k_0\le k\le k_0+4\) such that
\[
  |D_e^k G|\gg X^{-2k\rho}.
  \tag{29}\label{eq:derivative}
\]
To prove this, work at \(v_0\), suppress the place index and set
\[
  H_i=\Im w_i,\qquad
  u=\frac{\Re w_1-\Re w_2}{\sqrt{H_1H_2}},\qquad
  b=\frac{(H_1-H_2)^2}{H_1H_2}.
\]
Up to sign, the only part of \(G\) that varies in direction \(e\) is
\[
  f_b(u)=\operatorname{arcosh}(1+(u^2+b)/2).
\]
Here \(0<u^2+b\ll1\), \(b\ge0\), and translation by \(e\) differentiates in
\(u\) with factor \(-1/\sqrt{H_1 H_2}\). In fact \(H_i\ll X^{2\rho}\), so the
absolute value of this factor is at least a constant times \(X^{-2\rho}\).

For a uniform lower bound on derivatives of \(f_b\) itself, put
\(P=(u^2+b)(u^2+b+4)\) and \(g=f_b'=2u/\sqrt P\). We have
\(\max(|g|,|g'|)\gg1\). For \(u^2\ge b\) use \(g\), and otherwise use
\(g'=2(b(b+4)-u^4)/P^{3/2}\). Also
\[
  uP g'+(uP'/2-P)g=0.
  \tag{30}\label{eq:ode}
\]
The polynomial coefficients in \eqref{eq:ode} are monic of degrees \(5\) and \(4\),
respectively. Differentiate \(j+4\) times. The lowest derivative is
\(g^{(j)}\), and its coefficient is
\[
  5!\binom{j+4}{5}+4!\binom{j+4}{4}
    =\frac{(j+4)!(j+1)}{j!}.
\]
The coefficients of \(g^{(j+1)},\ldots,g^{(j+5)}\) are bounded in terms
of \(K\) for \(0\le j\le K\). Starting at \(j=k_0-2\) and descending to
zero therefore gives
\[
  |g|+|g'|
    \ll_K\max_{k_0-1\le i\le k_0+3}|g^{(i)}|
    =\max_{k_0\le k\le k_0+4}|f_b^{(k)}|.
\]
Multiplication by \((H_1H_2)^{-k/2}\) proves \eqref{eq:derivative}. The
recursion never divides by \(u\), \(b\) or \(P\). It works when either the horizontal
difference or the height difference vanishes. The support in \eqref{eq:phase}
excludes their simultaneous vanishing.

Take \(M=\lfloor X^{1/5}\rfloor\). For any segment \(\mathbf s+mV\), \(0\le m\le
M\), meeting the support, choose \(k\) from \eqref{eq:derivative} at one support
point on it. The entire segment has length \(O(X^{-1/20})\). Replacing \(e\) by
\(X^{1/4}V\) makes a directional error \(O(X^{-11/100})\). If \(\mathbf s_*\) is
the chosen support point, \eqref{eq:smooth} and multilinearity give, throughout
the segment,
\[
  \bigl|D_{X^{1/4}V}^{k}G(\mathbf s+mV)-D_e^kG(\mathbf s_*)\bigr|
    \ll X^{-1/20+10(K+1)\rho}=o(X^{-2K\rho}).
\]
The change of direction contributes \(O(X^{-11/100+10k\rho})\), and the change
of point uses one further derivative. Hence the real phase \(F(m)=T_0 G(\mathbf
s+mV)\) satisfies
\[
  \begin{gathered}
    X^{-b_0-1/100}\le |F^{(k)}(m)|\le X^{-b_0+1/100},\\
    b_0=k/4-\theta\in[1/2,2],\qquad 22\le k\le K.
  \end{gathered}
  \tag{31}\label{eq:segment}
\]
Here we used \(T_0 X^{-k/4}=X^{-b_0}\) and \(10K\rho<1/100\). Continuity makes
the sign of this derivative constant on the segment. The estimate permits the
choice of \(k\) to vary from segment to segment.

\subsection{Differencing on a segment}

\begin{lemma}\label{lem:difference}
Under \eqref{eq:segment}, on every subinterval of \([1,M]\) one has
\[
  \left|\sum_m e^{iF(m)}\right|
    \ll M X^{-\omega}.
  \tag{32}\label{eq:exponential}
\]
\end{lemma}

\begin{proof}
Write \(S\) for the sum in \eqref{eq:exponential}. Take \(r=k-2\) differences and let \(H=\lfloor X^{(b_0-1/8)/r}\rfloor\). Its
exponent lies between \(3/(8K)\) and \(3/32\), so \(H=o(M)\). Iterating the
elementary van der Corput inequality with shifts \(1\le h_i\le H\) gives
\[
  (|S|/M)^{2^r}\ll_K H^{-1}
    +H^{-r}\sum_{h_1,\ldots,h_r\le H} |S_{\mathbf h}|/M.
\]
In \(S_{\mathbf h}\) the phase is the iterated forward difference of \(F\), and
the interval is the intersection of the original interval with its corresponding
translates. Indeed extend by zero, average \(H\) translates, apply
Cauchy--Schwarz and expand the square. The diagonal gives \(O(1/H)\) after
normalization, and repeated squaring and Cauchy--Schwarz give the displayed
version.

Except for a proportion \(O_K(X^{-1/(32K)})\) of tuples, every \(h_i\ge H
X^{-1/(32K)}\). The second derivative of the differenced phase is
\[
  \int_0^{h_1}\cdots\int_0^{h_r}
  F^{(k)}(m+u_1+\cdots+u_r)\,du_r\cdots du_1.
\]
By the fixed sign and \eqref{eq:segment}, its absolute value is at least
\(c_K X^{-1/8-1/100-1/32}\) and at most \(X^{-1/8+1/100}\), where
\(c_K>0\).
For large \(X\) we may thus take \(X^{-0.18}\) and \(X^{-0.11}\)
as lower and upper bounds.

For completeness, suppose \(0<\lambda\le |f''|\le\mu<1\) on an
interval of length at most \(M\). We claim that
\[
  \left|\sum_m e^{if(m)}\right|\ll (1+M\mu)\lambda^{-1/2}.
\]
Write \(\Delta(x)=f(x+1)-f(x)\) whenever both arguments belong to
the interval. Since \(f''\) has constant sign, \(\Delta\) is monotone
and \(\lambda\le|\Delta'(x)|\le\mu\). First count the integers with
\[
  \dist(\Delta(m),2\pi\mathbb Z)\le\sqrt{\lambda}.
\]
There are \(O(1+M\mu)\) relevant multiples of \(2\pi\), each accounting
for \(O(1+\lambda^{-1/2})\) integers. On each complementary interval
the increments lie between two consecutive such neighborhoods.
The function \(1/(e^{it}-1)\) has supremum and total variation
\(O(\lambda^{-1/2})\) there, by integrating the bound
\(O(\dist(t,2\pi\mathbb Z)^{-2})\) for its derivative. Summing
\[
  e^{if(m)}
    =\frac{e^{if(m+1)}-e^{if(m)}}{e^{i\Delta(m)}-1}
\]
by parts proves the claim, allowing one last endpoint term.

With \(\lambda=X^{-0.18}\), \(\mu=X^{-0.11}\), the bound divided by
\(M\) is \(O(X^{-0.02})\). The other losses are \(O_K(X^{-1/(32K)})\)
for the exceptional tuples and \(O(H^{-1})\) for the diagonal. Since
\[
  2^{-K}\min\{1/50,\,1/(32K),\,3/(8K)\}>\omega,
\]
taking the \(2^r\)-th root proves \eqref{eq:exponential}.
\end{proof}

\subsection{Summing over the lattice}

By \eqref{eq:smooth} the supremum plus variation of the amplitude on a segment
is \(O(X^{100K\rho})\). Partial summation in \eqref{eq:exponential} therefore
saves \(X^{-\omega+100K\rho}\) relative to \(M\). To pass to the full sum use
the exact translation identity
\[
  \sum_{\mathbf s\in\mathcal L_{\mathbf r}} A(\mathbf s)
    =\frac1M\sum_{\mathbf s\in\mathcal L_{\mathbf r}}\sum_{m=1}^M
  A(\mathbf s+mV),
  \tag{33}\label{eq:translate}
\]
where \(A\) denotes the summand extended by zero. The same \(V\) works for every
starting point with the fixed first columns. Any contributing starting point
lies in an enlargement of \eqref{eq:support} with common determinant in a fixed
enlarged box, since \(M\|V\|\ll X^{-1/20}\). Bound \eqref{eq:starts} therefore
applies to these starting points. Using \eqref{eq:exceptional} and summing over
first columns and the fixed number of signs gives
\[
  \begin{aligned}
    \sum_n\chi(n/X^2)|U_J(n)|^2
    &\preceq X^{10d}\left\{X^{-d/20+9d\rho}
    + X^{-\omega+(100K+8d)\rho}\right\}\\
    &\preceq L^{10}X^{-\omega/2}.
  \end{aligned}
  \tag{34}\label{eq:second}
\]
Here \(d/20-9d\rho\ge\omega/2\) and
\(\omega-(100K+8d)\rho\ge\omega/2\). We can now state the signed
estimate in the variables of the pre-trace inequality.

\begin{proposition}\label{prop:signed}
For every point satisfying \eqref{eq:chart} and \eqref{eq:bulk}, and all weights
\(|w_n|\ll 1\), one has
\[
  \left|\sum_{n=pq}w_n S_{n^2}(k_*)\right|
    \preceq T^{1/2} L^6 X^{-\rho/2}.
  \tag{35}\label{eq:signed}
\]
\end{proposition}

\begin{proof}
Combining \eqref{eq:moment} with \eqref{eq:second} gives
\(\left|\sum_{n=pq}w_n U_J(n)\right|\preceq L^6X^{-\omega/4}\).
Restore the factor \(T^{1/2}\) and sum over the finitely many \(J\).
By \eqref{eq:factor}, \eqref{eq:proper}, \eqref{eq:height-error} and the
primitive-column restriction, the combined
error is \(\preceq T^{1/2}L^6X^{-\rho}\). Since
\(\omega/4>\rho/2\), this proves \eqref{eq:signed}.
\end{proof}

\section{From the signed estimate to the spectral exponent}\label{sec:exponents}

Substitute \eqref{eq:signed} in \eqref{eq:small}. For \(Y\le L^{11/10}\) this gives
\[
  |\phi_I(z)|^2\preceq T/L+
  T^{1/2}\big(1+L^{11/10}+L^2X^{-\rho/2}\big).
\]
The first term equals \(T^{5/6-\eta}\). The exponent of \(T\) in the last term is
\[
  5/6+2\eta-(1/6+\eta)\rho/(2d)\le 5/6-\eta,
\]
since \(3\eta\le(1/6+\eta)\rho/(2d)\). The middle terms are smaller
because \(1/2+(11/10)(1/6+\eta)<5/6-\eta\). In the complementary
range we shall prove in Section~\ref{sec:fourier} that
\[
  |\phi_I(z)|^2\preceq T^{1/3}+T/Y.
  \tag{36}\label{eq:cusp}
\]
For \(Y>L^{11/10}\) the exponent of \(T\) in \(T/Y\) is at most
\(1-(11/10)(1/6+\eta)<5/6-\eta\). Thus \eqref{eq:cusp} gives the same bound in
the cusps. Absorb the loss in \(\preceq\) into \(T^{\eta/2}\) to obtain
\[
  \|\phi\|_\infty^2\ll_F T^{5/6-\eta/2},\qquad
  \|\phi\|_\infty\ll_F\Lambda^{5/24-\eta/8}.
\]
It remains to establish \eqref{eq:cusp} and justify the passage between the two
Hecke conventions.

\section{The Fourier bound in every cusp}\label{sec:fourier}

For an adelic spherical newform of trivial central character,
\eqref{eq:cusp} follows from the totally real case of the Fourier bound in
\cite[\S8]{BHMM}. A form on a classical component for
\(\mathrm{SL}_2(O)\) need not have this adelic normalization. We give
the argument with the component and unit conventions of
Section~\ref{sec:charts}. This is the only section that uses global
\(L\)-function theory. We use the standard cuspidal decomposition and
multiplicity one for \(\mathrm{GL}_2\), the Whittaker expansion and its
unramified local formula, and the Rankin--Selberg continuation,
functional equation, pole and nonvanishing theorems for cuspidal
pairs (see \cite{GH,JS}).

\subsection{A bounded number of adelic vectors}\label{sec:components}

Fix an ideal \(\mathfrak q\) such that every totally positive unit
congruent to \(1\) modulo \(\mathfrak q\) is a square of a unit. For
each nonsquare class in the finite group \(O^\times/(O^\times)^2\),
choose a prime of odd residue characteristic at which a representative
is a nonsquare. Such a prime exists by Chebotarev applied to the
quadratic extension obtained by adjoining its square root. The product
of the chosen primes works. If every totally positive unit is a square,
we may take \(\mathfrak q=O\). In particular this holds for narrow class
number one, since then the unit signature map is surjective and
\(|O^\times/(O^\times)^2|=2^d\). Set
\[
  K_f^0=\mathrm{GL}_2(\widehat O),\qquad
  K_f^1=\{k\in K_f^0:\det k\equiv 1\bmod\mathfrak q\}.
\]
Use the automorphic quotient of \(\mathrm{GL}_2(\mathbb A_F)\) by
\(\mathrm{GL}_2(F)\) on the left, and by the archimedean center,
\(\prod_v\mathrm{SO}(2)\) at infinity and \(K_f^1\) on the right. The
determinant and strong approximation for \(\mathrm{SL}_2\) identify its
components with the narrow ray classes modulo \(\mathfrak q\). On the positive
identity component, the group acting on \(\mathbb H^d\) consists of the integral
invertible matrices of totally positive unit determinant congruent to 1 modulo
\(\mathfrak q\). Dividing each by a scalar unit gives exactly the action of
\(\Gamma\).

Extend \(\phi\) by zero on the other components. Its norm differs by a fixed
factor, and it is cuspidal. Indeed the unipotent integration stays within a
component, and by additive strong approximation the constant terms there are the
classical constant terms at the rational cusps. The center remaining after
dividing by the archimedean center and the fixed central compact subgroup is
finite, by finiteness of ray classes. Thus its characters are unitary of bounded
conductor.

\paragraph{Prime elements.}

For a prime element \(p\gg0,\ p\equiv1\bmod\mathfrak q\), the normalized
spherical Hecke operator at \((p)\) preserves each component and acts by \(H_p\)
on the identity component. To see this, the finite right cosets in the
correspondence are indexed by index-\((p)\) sublattices in \(O^2\). Choose a
basis matrix \(A\) of determinant \(p\) for each. At the primes dividing
\(\mathfrak q\) this matrix satisfies the compact determinant condition.
Elsewhere the image lattice specifies its coset. Left multiplication by
\(A^{-1}\) returns to the same finite representative and acts by \(A^{-1}\) at
infinity. Hence the extension is a joint eigenvector at these primes.

We show that at fixed archimedean eigenvalues and compact types only \(O_F(1)\)
irreducible representations occur in this eigenspace. For two constituents
\(\pi,\pi'\) let \(C\) be the narrow ray group and \(\chi\) range over its
characters, viewed as Hecke characters. Write \(\lambda_\pi(\mathfrak p)\) for
the normalized unramified Hecke eigenvalue. The Rankin--Selberg pole and
nonvanishing theorems on \(\Re s=1\) give, as \(s\downarrow1\) through real
values,
\[
  \begin{aligned}
    &\sum_{\substack{\mathfrak p\nmid\mathfrak q\\ {[\mathfrak p]=1\ \mathrm{in}\ C}}}
    \frac{\Re\bigl(\lambda_\pi(\mathfrak p)\overline{\lambda_{\pi'}(\mathfrak p)}\bigr)}
    {(N\mathfrak p)^s}\\
    &\qquad =
    \frac{\#\{\chi:\pi\otimes\chi\simeq\pi'\}}{|C|}
    \log\frac1{s-1}+O_{\pi,\pi',F}(1).
  \end{aligned}
  \tag{37}\label{eq:twists}
\]
Indeed, average the logarithms of the absolute values of the partial
Rankin--Selberg functions of \(\pi\otimes\chi\) against \(\widetilde{\pi'}\).
Character orthogonality selects the indicated primes in the linear terms. Terms
of degree at least two are absolutely summable even at 1 by the Blomer--Brumley
bound~\cite[Theorem~1]{BB} \(7/64<1/4\) for the unramified parameters, since
\(2(1-2\cdot7/64)>1\). The omitted local factors are regular and nonzero there.
The pole is simple precisely in the indicated case.

For the pair \((\pi,\pi)\) the coefficient is positive. The left side
for \((\pi,\pi')\) agrees with that for \((\pi,\pi)\) because the chosen
prime eigenvalues agree. Comparing the coefficients
of the logarithm shows that all constituents are among the finite list of twists
of one of them. It would also suffice to know agreement at degree-one primes in
this ray class, since the other primes give a bounded sum by the same estimate.
This comparison uses fixed representations throughout and requires no uniform
zero-free region.

By cuspidal multiplicity one, each such representation occurs once. The
\(K_f^1\)-fixed vectors decompose by the finite abelian quotient
\(K_f^0/K_f^1\). A determinant character at a finite place can be extended from
local units to the field's multiplicative group with value 1 on a uniformizer.
Untwisting by it gives a spherical line, of dimension at most one by local
uniqueness. At a real place the weight-zero space also has dimension at most
one, allowing either reflection parity. Thus the original extension is a sum of
\(O_F(1)\) orthogonal vectors, each of bounded norm and of a single determinant
character type at the finite places. All have the given joint Laplace
eigenvalues. This argument avoids assuming that restriction to one component
preserves a newform normalization.

\paragraph{Determinant-one Hecke operators.}
Suppose instead that we have eigenconditions only for the spherical
\(\mathrm{SL}_2\) algebras. The same extension by zero applies. Here one can
replace \eqref{eq:twists} by the following standard consequence of the adjoint
lift. At each \(\mathfrak p\nmid\mathfrak q\) the spherical \(\mathrm{SL}_2\)
double coset of \(\operatorname{diag}(\varpi,\varpi^{-1})\) preserves the
component. Its action there is the classical determinant-one correspondence, by
strong approximation for \(\mathrm{SL}_2\). More explicitly, its right cosets
can be represented by rational determinant-one matrices integral away from
\(\mathfrak p\), by density in the finite adeles.

On a \(\mathrm{GL}_2(O_{\mathfrak p})\)-fixed line this sum of translates equals
the \(\mathrm{GL}_2\) double-coset sum for the same diagonal matrix. In fact
every compact factor on the left can be written as a determinant-one compact
factor times a diagonal unit commuting with that matrix, and two determinant-one
representatives coincide modulo the larger compact precisely when they coincide
modulo the smaller one. If the Satake parameters are \(\alpha,\beta\) and
\(q=N\mathfrak p\), its unnormalized eigenvalue is
\[
  q(\alpha/\beta+1+\beta/\alpha)-1.
\]
To obtain this expression, separate the scalar coset from the index-\(q^2\)
Hecke sum and translate by the inverse scalar uniformizer. The eigenvalue
determines \(\alpha/\beta+\beta/\alpha\), hence the unordered adjoint
Satake parameters \(\{1,\alpha/\beta,\beta/\alpha\}\). All constituents
therefore have identical adjoint parameters at almost all primes. The
Gelbart--Jacquet lift~\cite{GJ} and strong multiplicity one for isobaric
sums~\cite{JS} identify the adjoint lifts. Ramakrishnan's adjoint-fiber
theorem~\cite[Theorem~4.1.2]{Ram} then implies that the constituents are
Hecke-character twists of one another.

Only boundedly many twists are possible. At finite places any two such local
representations are twists of spherical representations by characters of
conductor dividing \(\mathfrak q\). A twist between them has conductor dividing
\(\mathfrak q\), since a character twist of a spherical generic representation
is spherical only for an unramified character, by the unramified principal
series description. At infinity the twisting character has square one by the
archimedean central characters. Thus it factors through the fixed narrow ray
group.

Decompose into the bounded number of compact-type lines as above. Each restricts
on the identity component to a prime-element eigenform for the primes used in
Section~\ref{sec:amplification}, or is zero there. Its restricted norm is
bounded by a fixed multiple of its adelic norm. Apply
Sections~\ref{sec:amplification}--\ref{sec:exponents} to each nonzero
restriction after normalization for the range \eqref{eq:bulk}, and
Sections~\ref{sec:coefficients}--\ref{sec:sum} directly to the adelic lines for
the complementary range. The triangle inequality costs only a field constant.

\subsection{Whittaker normalization and the coefficient mean square}\label{sec:coefficients}

Fix one of these vectors \(f\) in a representation \(\pi\), normalized
to have norm one in its central-character space. Denote its restriction
to the chart by \(f_I\), and write \(\lambda^0(\mathfrak m)\) for the
multiplicative coefficients of the locally untwisted spherical parameters. Only
the absolute values will matter. The local twists are unitary, need not fit
together globally, and cancel in the tensor with the contragredient. The finite
Euler products give
\[
  D(s)=\sum_{\mathfrak m\ne0}\frac{|\lambda^0(\mathfrak m)|^2}{(N\mathfrak m)^s}
    =\frac{L_f(s,\pi\times\widetilde\pi)}{\zeta_F(2s)}
  \quad(\Re s>1),
  \tag{38}\label{eq:dirichlet}
\]
where the sum runs over integral ideals and \(L_f\) omits the archimedean
factors. Locally \eqref{eq:dirichlet} is the geometric series identity for the
squares of the absolute values of the complete symmetric polynomials in the two
Satake parameters. It holds at the primes of the modulus as well since the local
representation there is a character twist of an unramified one.

Take the standard additive character of conductor
\(\mathfrak d^{-1}\), where \(\mathfrak d\) is the different. In the
chart \(\sigma_I z\), left translation by \(\sigma_I^{-1}\) gives the
finite lattice \(I\oplus I^{-1}\) after completion. Choose a finite
idele \(\iota\) with \(\iota\widehat O=I\widehat O\). Then
\[
  \sigma_I^{-1}=\operatorname{diag}(\iota,\iota^{-1})\,k_f
  \quad\text{at the finite places},\qquad
  k_f\in\mathrm{SL}_2(\widehat O)\subset K_f^1.
\]
Indeed the diagonal matrix and \(\sigma_I^{-1}\) carry
\(\widehat O^2\) onto the same lattice and both have determinant one.
The compact factor fixes the vector and a central scalar contributes
only a phase. The finite diagonal argument is therefore \(\iota^2\).
The global Whittaker expansion and the spherical local formula give
the bound
\[
  |f_I(z)|\le |c_\pi|
  \sum_{0\ne \xi\in I^{-2}\mathfrak d^{-1}}
  \frac{|\lambda^0((\xi)I^2\mathfrak d)|}{\sqrt{N((\xi)I^2\mathfrak d)}}
  \prod_v |W_v(\xi_v y_v)|,
  \tag{39}\label{eq:expansion}
\]
where \(c_\pi\) is the common Whittaker coefficient and, up to fixed numerical factors,
\[
  W_v(u)=
  \frac{|u|^{1/2} K_{it_v}(2\pi |u|)}
  {|\Gamma(1/2+it_v)\Gamma(1/2-it_v)|^{1/2}}.
\]
Here \(K_{it_v}\) is the modified Bessel function, and a possible sign character
has been removed. With this normalization, \(\int_{\mathbb
R^\times}|W_v(u)|^2d^\times u\) is a fixed positive constant, by the Mellin
integral for a product of two \(K\)-Bessel functions.

The unconditional estimates we use are
\[
  |c_\pi|\ll_{F,\epsilon}T^\epsilon,\qquad
  D(1+\epsilon)\ll_{F,\epsilon,\epsilon'}T^{\epsilon'}
  \quad(\epsilon,\epsilon'>0).
  \tag{40}\label{eq:analytic}
\]
For the first, unfolding the level-one spherical Eisenstein series against the
absolute square gives
\[
  1\asymp_F |c_\pi|^2\operatorname*{Res}_{s=1}D(s).
\]
Indeed the absolute square is invariant under the full finite compact group and
the center. Unfolding the section of height to the power \(s\), unipotent
orthogonality followed by summing over \(F^\times\) gives the product integral
of the squared Whittaker function against \(|y|^{s-1}d^\times y\). Its finite
factors give \eqref{eq:dirichlet} up to the fixed different factor, and the
infinite factors at 1 are the displayed constant integrals. The Eisenstein
residue is a fixed positive constant.

The unconditional residue bound of Blomer and Harcos~\cite[proof of Lemma~3]{BH} gives
\(\operatorname{Res}_{s=1}L_f(s,\pi\times\widetilde\pi)\gg_{F,\epsilon}
C(\pi)^{-\epsilon}\) for unitary central character. Here the analytic conductor
\(C(\pi)\) is polynomial in \(T\), since the finite types are fixed. This proves
the first estimate, with a possibly ineffective constant.

For the second estimate, first \(D(1+\epsilon/2)\ll_{F,\epsilon} T^B\) for some
\(B\) by the usual polynomial vertical-strip bound from the Rankin--Selberg
functional equation. More explicitly, use absolute convergence with uniform
bounds on \(\Re s=2\) from \(7/64\), the functional equation on \(\Re s=-1\)
with Stirling's bound, and the Phragm\'en--Lindel\"of principle after removing
poles of the finite \(L\)-function. At possible bounded gamma arguments the
inverse gamma factors are bounded and the reflected numerator is in the right
half-plane. The conductor is polynomial in \(T\).

For any fixed integer \(A\ge1\), at a prime of norm \(q\) the tail of its
\(D(1+\epsilon)\) factor after the 1 is
\(O_\epsilon(q^{-1-\epsilon+2\cdot7/64})\). For large enough \(q\) depending on
\(A,\epsilon\), raising the factor to \(A\) multiplies this tail by at most
\(2A\le q^{\epsilon/2}\), which is absorbed by the tail at \(1+\epsilon/2\). The
remaining bounded primes cost a constant. Hence
\(D(1+\epsilon)^A\ll_{A,F,\epsilon}D(1+\epsilon/2)\), and \eqref{eq:analytic}
follows by taking \(A>B/\epsilon'\).

\subsection{A positive Poincar\'e series for each cusp}\label{sec:positive}

Keep \(f\) and \(f_I\) as in Section~\ref{sec:coefficients}. Let
\(\Gamma_{I,\infty}\) be the stabilizer of infinity in \(\Gamma_I\). For \(H>0\) form the incomplete Eisenstein series
\[
  \mathcal P_H(z)=\sum_{\gamma\in\Gamma_{I,\infty}\backslash\Gamma_I}
  Y(\gamma z)\,B(Y(\gamma z)/H),
  \tag{41}\label{eq:poincare}
\]
where \(Y(w)=\prod_v\Im w_v\) and \(B\ge0\) is a smooth compactly supported
function on the positive half-line specified below. This amplifies the height
range \(Y\asymp H\) by a factor of order \(H\). The unit squares preserve the
product, so the summand descends to the stabilizer quotient.

For \(0<a<1/4\), replace each summand by its majorant \(O_{B,a}(H^{-a}Y(\gamma
z)^{1+a})\). The series of these powers is dominated, up to a fixed factor, by
the full adelic spherical Eisenstein series with section of height to the power
\(1+a\), at the representative \((g_z,\sigma_I^{-1})\) with \(g_z i=z\) at
infinity. Indeed the classical cosets inject into
\(B_2(F)\backslash\mathrm{GL}_2(F)\), with \(B_2\) the upper triangular group.
For \(\gamma\in\Gamma_I\), the finite component \(\gamma\sigma_I^{-1}\) belongs
to \(\sigma_I^{-1}K_f^0\), hence has constant finite height.

All terms are positive. Integrating on this component costs a fixed factor
relative to the adelic integral of the positive majorant by the finite component
and center description in Section~\ref{sec:components}. The unfolding used for
\eqref{eq:analytic}, now at \(1+a\), gives
\[
  \int_{\Gamma_I\backslash\mathbb H^d} |f_I|^2\mathcal P_H\,d\mu
    \ll_{F,B,a,\epsilon} H^{-a} T^{a+\epsilon}.
  \tag{42}\label{eq:integral}
\]
Here the archimedean product of Mellin integrals is \(O_{F,a}(T^a)\). More
precisely, for \(|b|\le1/4\),
\[
  \int_0^\infty |W_v(u)|^2 u^b\frac{du}{u}\asymp_b T_v^b.
\]
The Mellin formula is
\[
  \int_0^\infty K_{it}(x)^2 x^{s-1}\,dx
    = 2^{s-3}\frac{\Gamma(s/2)^2\Gamma(s/2+it)\Gamma(s/2-it)}
  {\Gamma(s)}.
\]
Use \(s=1+b\), the normalization in \eqref{eq:expansion}, and Stirling's
formula. Complementary parameters satisfy \(|\Im t_v|\le7/64\) by
Blomer--Brumley~\cite[Theorem~1]{BB}, so all these integrals converge uniformly
in that range. Using \(b=-1/4\) below \(cT_v\) and \(b=1/4\) above \(CT_v\)
shows that the two tails for \(b=0\) together have mass \(O(c^{1/4}+C^{-1/4})\).
Hence for fixed sufficiently small \(c>0\) and large \(C\), the mass on
\([cT_v,CT_v]\) is bounded below by a positive constant.

Write the Fourier expansion underlying \eqref{eq:expansion} as
\[
  f_I(z)=\sum_{\xi\ne0} C_I(\xi)\,e^{2\pi i\sum_v \xi_v x_v}
  \prod_v W_v(\xi_v y_v),
  \qquad \xi\in I^{-2}\mathfrak d^{-1}.
\]
The coefficients \(C_I(\xi)\) include the sign factors. Invariance of
\(f_I\) under \(\operatorname{diag}(u,u^{-1})\) gives
\(C_I(u^2\xi)=C_I(\xi)\) for every unit \(u\).

Unfold \eqref{eq:poincare} itself. Integration in \(x\) modulo \(I^2\) gives the
sum of squares by orthogonality. The factor \(Y\) in the summand converts
\(\prod dy_v/y_v^2\) to \(\prod dy_v/y_v\). The remaining quotient in \(y\) is
by unit squares. Grouping frequencies by these orbits tiles the full positive
orthant in \(y\) for each representative. Thus the integral in
\eqref{eq:integral} equals a fixed positive multiple of
\[
  \sum_{\xi\bmod (O^\times)^2}|C_I(\xi)|^2
  \int_{(0,\infty)^d} B\!\left(\frac{\prod_v u_v}{(N\xi)H}\right)
  \prod_v |W_v(u_v)|^2\,\frac{du_v}{u_v},
\]
where \(\xi\ne0\) and \(u_v=|\xi_v|y_v\). Put \(D_I=N(I^2\mathfrak d)\),
\(m_\xi=D_I N\xi\), an integer at least 1. For a dyadic \(M\ge1\) take \(H=D_I
T/M\) and \(B\ge1\) on \([c^d/2,C^d]\). For \(M\le m_\xi<2M\) we have
\((N\xi)H=m_\xi T/M\in[T,2T)\), so the integrals are bounded below by the mass
just established. This proves the unit-orbit estimate
\[
  \sum_{\substack{\xi\bmod (O^\times)^2\\ M\le m_\xi<2M}}
  |C_I(\xi)|^2\ll_{F,a,\epsilon} M^a T^\epsilon.
  \tag{43}\label{eq:orbit}
\]

\subsection{Summation with independent spectral parameters}\label{sec:sum}

We use the real Whittaker bound of Blomer--Harcos--Maga--Mili\'cevi\'c
\cite[\S8, (8.5)]{BHMM}. With our \(T_v\) it takes the form
\[
  |W_v(u)|\ll
  \begin{cases}
    \min\bigl\{T_v^{1/6},\,T_v^{1/4}\bigl|2\pi|u|-T_v\bigr|^{-1/4}\bigr\},
    & |u|\le T_v,\\
    \exp(-c |u|),& |u|>T_v.
  \end{cases}
  \tag{44}\label{eq:whittaker}
\]
Indeed replacing \(\max(1/2,|t_v|)\) by \(T_v\) moves the turning point by
\(O(1)\), within the capped interval of width \(\asymp T_v^{1/3}\). The extra
bounded or exponentially decaying range is harmless. The constant \(c>0\) can be
decreased. The implied constant is uniform for the complementary parameters
above.

For the majorant \eqref{eq:expansion} we may multiply \(y\) by any totally
positive unit by reindexing \(\xi\). In particular, by the unit theorem in
Section~\ref{sec:charts}, use unit squares to arrange
\[
  y_v\asymp T_v^{\log Y/\log T}.
  \tag{45}\label{eq:balance}
\]
Apply Cauchy--Schwarz to the Fourier expansion of Section~\ref{sec:positive},
putting \(\prod_v(1+|\xi_v y_v|)^{-e}\) on the coefficient side for small
\(e>0\). At fixed \(\mathfrak m=(\xi)I^2\mathfrak d\) and
\(2^{\ell_v}\le1+|\xi_v y_v|<2^{\ell_v+1}\), the number of generators is
\[
  \ll_{F,e}\left(\frac{\prod_v2^{\ell_v}}{Y N\mathfrak m}\right)^e.
\]
Indeed the logarithms of their absolute values are translates of the unit
lattice with a bounded sign multiplicity, in a simplex of side at most a
constant plus \(\log(\prod_v2^{\ell_v}/(Y N\mathfrak m))\). The ratio is bounded
below on a nonempty box. On summing the squared coefficient weights over the
\(\ell_v\) by geometric series, each unit-square orbit costs \(O_{F,e}((Y
m_\xi)^{-e})\) times its squared coefficient. Using \eqref{eq:orbit} with
\(a=e/2\), the squared coefficient side is
\[
  \ll_{F,e,\epsilon} Y^{-e}T^\epsilon
  \sum_{M=1,2,4,\ldots} M^{-e/2}
    \ll_{F,e,\epsilon} T^\epsilon
\]
since \(Y\gg1\).

For the other side, partition \(|\xi_v|\le T_v/y_v\) by sign and by
\[
  k\le \left|\,|\xi_v|-\frac{T_v}{2\pi y_v}\right|<k+1,
  \qquad k=0,1,\ldots.
\]
Split at the turning point on each half-axis. Each resulting interval has length
at most one. Each product of these intervals has \(O_F(1)\) lattice points by
\eqref{eq:box}. Outside, use intervals \(kT_v/y_v<|\xi_v|\le(k+1)T_v/y_v,\
k\ge1\). By \eqref{eq:box} for mixed products of intervals the count is bounded
by a fixed constant times the product of \(1+T_v/y_v\) over outside coordinates.
The sum of the squared Whittaker majorants with the reciprocal weights therefore
factors up to a fixed constant. In \eqref{eq:whittaker} use the cap for the zero
bin and the distance to the turning point for \(k\ge1\). Each inside sum is
bounded by
\[
  \ll_e T_v^{2e}
  \left(T_v^{1/3}+\sum_{1\le k\le 1+T_v/y_v}
  T_v^{1/2}(k y_v)^{-1/2}\right)
    \ll_e T_v^{2e}(T_v^{1/3}+T_v/y_v)
\]
with only the zero bin needed for \(T_v/y_v<1\). The outside sum satisfies
the same bound by exponential decay, since its \(k\)-th interval costs \(\ll_e
(1+T_v/y_v)(1+(k+1)T_v)^{2e}e^{-2ckT_v}\).

By \eqref{eq:balance} either \(T_v/y_v\gg T_v^{1/3}\) at every place or
\(T_v/y_v\ll T_v^{1/3}\) at every place, according as \(Y\le T^{2/3}\) or the
reverse. The squared Whittaker side is consequently
\(\ll_{F,e}T^{2e}(T^{1/3}+T/Y)\). Combining the two sides, taking \(e\)
arbitrarily small, and summing over the bounded number of vectors proves
\eqref{eq:cusp}. Together with Section~\ref{sec:exponents} and the reduction in
Section~\ref{sec:components}, this completes the proof of
Theorem~\ref{thm:main}.\hfill\(\square\)

\clearpage
\section*{Scope of the computations}
The accompanying program \texttt{verify.py} checks finite examples of
the multiplicities in \eqref{eq:factor}, the hyperbolic displacement
identity and the rank in \eqref{eq:lattice} over
\(\mathbb Q(\sqrt5)\). It also checks the polynomial identities behind
\eqref{eq:ode} and the exponent inequalities in sample degrees using
exact arithmetic. The analytic estimates, including the signed bound
\eqref{eq:signed}, depend on the proofs above and are beyond the scope
of these tests.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\phantomsection
\pdfbookmark[1]{References}{references}


\begin{thebibliography}{99}

\bibitem{BB}
V.~Blomer and F.~Brumley,
\emph{On the Ramanujan conjecture over number fields},
\href{https://doi.org/10.4007/annals.2011.174.1.18}{Ann. of Math. (2)
\textbf{174} (2011), no.~1, 581--605}.

\bibitem{BH}
V.~Blomer and G.~Harcos,
\emph{Twisted \(L\)-functions over number fields and Hilbert's eleventh problem},
\href{https://doi.org/10.1007/s00039-010-0063-x}{Geom. Funct. Anal.
\textbf{20} (2010), no.~1, 1--52}.
\href{https://arxiv.org/abs/0904.2429}{arXiv:0904.2429}.

\bibitem{BHMM}
V.~Blomer, G.~Harcos, P.~Maga and D.~Mili\'cevi\'c,
\emph{The sup-norm problem for \(\mathrm{GL}(2)\) over number fields},
\href{https://doi.org/10.4171/JEMS/916}{J. Eur. Math. Soc. (JEMS)
\textbf{22} (2020), no.~1, 1--53}.
\href{https://arxiv.org/abs/1605.09360}{arXiv:1605.09360}.

\bibitem{GJ}
S.~Gelbart and H.~Jacquet,
\emph{A relation between automorphic representations of \(\mathrm{GL}(2)\)
and \(\mathrm{GL}(3)\)},
\href{https://doi.org/10.24033/asens.1355}{Ann. Sci. \'Ecole Norm. Sup.
(4) \textbf{11} (1978), no.~4, 471--542}.

\bibitem{GH}
D.~Goldfeld and J.~Hundley,
\emph{Automorphic Representations and \(L\)-Functions for the General
Linear Group}, vol.~1, Cambridge Studies in Advanced Mathematics
\textbf{129}, Cambridge University Press, Cambridge, 2011.

\bibitem{HH}
J.~Hou and X.~Huang,
\emph{\(L^q\)-norm bounds for arithmetic eigenfunctions via microlocal
Kakeya--Nikodym estimate}, preprint, 2026.
\href{https://arxiv.org/abs/2602.05697}{arXiv:2602.05697}.

\bibitem{Iwaniec}
H.~Iwaniec, \emph{Spectral Methods of Automorphic Forms}, 2nd ed.,
Graduate Studies in Mathematics \textbf{53}, American Mathematical
Society, Providence, RI, 2002.

\bibitem{JS}
H.~Jacquet and J.~A.~Shalika,
\emph{On Euler products and the classification of automorphic
representations I}, \href{https://doi.org/10.2307/2374103}{Amer. J. Math.
\textbf{103} (1981), no.~3, 499--558}, and
\emph{On Euler products and the classification of automorphic forms II},
\href{https://doi.org/10.2307/2374050}{ibid., no.~4, 777--815}.

\bibitem{Ki}
H.~Ki, \emph{\(L^4\)-norms and sign changes of Maass forms},
\href{https://doi.org/10.4007/annals.2026.204.2.5}{Ann. of Math. (2)
\textbf{204} (2026), no.~2, 741--775}.

\bibitem{PW}
Q.~Peng and P.~Wu,
\emph{Breaking the 5/24 Sup-Norm Barrier for Hecke--Maass Cusp Forms
on the Full Modular Surface}, Zenodo, 2027.
\href{https://doi.org/10.5281/zenodo.25874409}{doi:10.5281/zenodo.25874409}.

\bibitem{Ram}
D.~Ramakrishnan,
\emph{Modularity of the Rankin--Selberg \(L\)-series, and multiplicity
one for \(\mathrm{SL}(2)\)},
\href{https://doi.org/10.2307/2661379}{Ann. of Math. (2)
\textbf{152} (2000), no.~1, 45--111}.
\href{https://arxiv.org/abs/math/0007203}{arXiv:math/0007203}.

\bibitem{Zhu}
T.~Zhu,
\emph{The random wave conjecture for the fourth moment of Hecke--Maass
forms}, preprint, 2026.
\href{https://arxiv.org/abs/2612.39693}{arXiv:2612.39693}.

\end{thebibliography}
\end{document}